\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1.02in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\QQ}{Q^{+}}
\newcommand{\CalC}{\mathcal C}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\title{A countable nonlattice has orthomodular interval logic: Jen\v ca's conjecture via Harding's completion criterion}
\author{\begin{tabular}{c}
GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
Claude Opus 5.5 (Anthropic) at effort max
\end{tabular}}
\date{10 December 2026}
\hypersetup{pdftitle={A countable nonlattice has orthomodular interval logic: Jenca's conjecture via Harding's completion criterion},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Opus 5.5 (Anthropic) at effort max}}
\begin{document}
\maketitle
\begin{abstract}
A countable bounded nonlattice can have orthomodular logic of proper intervals, as Jen\v ca conjectured. We construct one by deleting a point from a product of two compact countable chains. Its interval logic is unchanged by the deletion, and its full support lattice remains orthomodular when Grothendieck's point symbols are included. A deletion lemma and an identification of interval logic with the MacNeille completion of the Kalmbach orthoposet bring Harding's completion criterion to bear. For posets in which every chain is finite, Dacey's basis criterion gives an exact characterization: the full support lattice is orthomodular if and only if every pair bounded above has a join, and dually for meets. For arbitrary posets, that lattice is Boolean if and only if the nonisolated elements form a chain. Principal-interval counterexamples delimit the hypotheses of the classification.
\end{abstract}

\section{Which orders have orthomodular supports?}

Jen\v ca showed that the proper intervals of a finite bounded poset have orthomodular logic precisely when the poset is a lattice. At the end of his paper he conjectured that the converse implication from orthomodularity to existence of lattice operations fails for infinite bounded posets \cite[Theorem 4.10 and Conjecture 1]{Jenca}. To state an example, let $\QQ(P)$ denote the pairs $[u,v]$ with $u<v$ in a poset $P$. Two such \emph{proper quotients} satisfy $[u,v]\perp[r,s]$ if $v\le r$ or $s\le u$.
For any such relation on $E$, put $A^\perp=\{e\in E:\forall a\in A,\ e\perp a\}$ and $\cl A=A^{\perp\perp}$. The closed sets $\CalC(E)$ form a complete ortholattice: intersection is meet, closure of union is join, and the polar is orthocomplementation \cite[\S3]{Jenca}. Orthomodularity means $B=A\vee(B\cap A^\perp)$ whenever $A\subseteq B$ are closed.

\begin{theorem}[Jen\v ca's conjecture]\label{thm-forms-puncture}
Put $D=\{0\}\cup\{\pm 1/n:n\ge1\}$ with its usual linear order, and let $P$ be $D\times D$ in product order with the origin removed. Then $P$ is a countable bounded nonlattice. Restriction of proper quotients induces an isomorphism of complete ortholattices from $\CalC(\QQ(D\times D))$ onto $\CalC(\QQ(P))$. Both logics are orthomodular. The full point-and-interval support ortholattice $\Sigma(P)$ defined below is likewise orthomodular.
\end{theorem}

Countability is the least possible cardinality of an example by Jen\v ca's finite theorem. The two coordinates explain how a join can disappear without changing the logic of intervals: the least upper bound is a single point, while intervals ending there can be tested from arbitrarily close endpoints.

In \emph{Vers une g\'eom\'etrie des formes}, Grothendieck describes how two strata can be disjoint even when their closures share an endpoint. His ordered-set example assigns a symbol $p_x$ to each $x$ of a poset $L$ and a symbol $i_{ab}$ to each pair $a<b$. The resulting set $M(L)$ has the following symmetric, irreflexive relation \cite[cote 156-8, scans 90--96, 105--106]{Groth}:
\[
\begin{aligned}
p_x\perp p_y&\iff x<y\text{ or }y<x,\\
p_x\perp i_{ab}&\iff x\le a\text{ or }b\le x,\\
i_{ab}\perp i_{cd}&\iff b\le c\text{ or }d\le a.
\end{aligned}
\]
Write $\Sigma(L)=\CalC(M(L))$.

\begin{theorem}\label{thm-forms-class}
Suppose every chain of $L$ is finite. Then $\Sigma(L)$ is orthomodular precisely when every pair with a common upper bound has a least upper bound and every pair with a common lower bound has a greatest lower bound. For arbitrary $L$, $\Sigma(L)$ is Boolean precisely when the elements of $L$ comparable with some distinct element form a chain.
\end{theorem}

Call the first order condition the \emph{conditional lattice} property. The theorem allows infinitely many elements, arbitrarily long finite chains, several components and either or both missing endpoints. In a finite bounded poset the condition simply asks for a lattice. A pair of distinct incomparable isolated points illustrates the qualification in the Boolean criterion: the two point symbols have no orthogonality and there are exactly two supports. The empty poset has one support. We allow the one-element Boolean algebra.

The interval-only part of Grothendieck's example is exactly this space. Michel Hua pointed out this connection with Jen\v ca's work; he also computes supports in Grothendieck's example \cite[Th\'eor\`eme~87.3 and Contre-exemple~87.4, pp.~419--420]{Hua}. For a finite bounded $P$, Jen\v ca proved that $\CalC(\QQ(P))$ is orthomodular exactly when $P$ is a lattice. For bounded $P$ of any cardinality its logic is Boolean exactly when $P$ is a chain \cite[Theorems 4.10, 4.12]{Jenca}. The point symbols change the conclusion without bounds. For example, in a poset whose longest chain has two elements the proper quotients are pairwise nonorthogonal; the point symbols distinguish the four-point obstruction in Example~\ref{ex-forms-square}.

Let $S(L)$ replace each $x$ by $x^-<x^+$, ordering both copies of $x$ below both copies of $y$ when $x<y$. For a bounded poset $P$, write $K(P)$ for Kalmbach's orthoposet of finite even chains, including the empty chain. Regard its elements as finite lists of closed intervals $[a_j,b_j]$ with $a_j<b_j<a_{j+1}$. Order lists by containment of each block in a block of the other list. Complementation toggles the two extreme points of $P$ in the endpoint list \cite[\S1 and Proposition 3.1]{Harding}. For a one-element poset we take its even-chain orthoposet to have one element.
\begin{theorem}\label{thm-forms-completion}
For every poset $L$, the trace on the quotients $[x^-,x^+]$ and $[a^+,b^-]$ identifies $\CalC(\QQ(S(L)))$ with $\Sigma(L)$. For any bounded $P$, $\CalC(\QQ(P))$ is the MacNeille completion of $K(P)$, under the map sending a list of blocks to all proper quotients contained in its blocks.
\end{theorem}
The MacNeille completion is the complete lattice containing an order-embedded copy of the poset that is both join-dense and meet-dense. Theorem~\ref{thm-forms-completion} extends Jen\v ca's finite-lattice description by even chains \cite[Theorem 5.2]{Jenca}. His Theorem~5.3 embeds the MacNeille completion of $P$ into the logic. Here completion of $K(P)$ gives the entire logic.

\begin{corollary}\label{cor-forms-harding}
For a bounded lattice $L$, put $P=S(L)$. Then $\Sigma(L)$ is orthomodular if and only if the following condition holds in $P$. For two intersections $A,B$ of families of closed order intervals with $\varnothing\ne A\subsetneq B$, there exist $u<v$ in $B$ such that $u$ bounds $A$ above or $v$ bounds $A$ below. In particular $\Sigma(L)$ is orthomodular for every complete lattice $L$. On Harding's countable distributive lattice $(\omega+\omega^*)\times\{0,1\}$ it fails to be orthomodular.
\end{corollary}

\section{Proof overview}

The example in Theorem~\ref{thm-forms-puncture} uses a complete lattice with one missing point. A strict coordinate inequality detecting failure of orthogonality persists when the missing endpoint moves a short way into its interval. To keep the same argument after adjoining point symbols, leave just the missing centre unsplit in the larger order. The resulting ambient lattice is still complete.\par A test quotient disjoint from each piece of a concatenation must lie on the same side of all its pieces. This lets the point symbols recover every quotient of the split order. In a bounded order the gaps between a finite chain of blocks describe its polar. Single blocks then generate all closed sets by joins, and their complements give meet-density.

To recognize orthomodularity without endpoints, first adjoin endpoints to a conditional lattice. In the larger space each closed set is a union of blocks with separated endpoints when the order has no infinite chain. Returning to the original space truncates the first and last blocks. A maximal orthogonal family still traverses each truncated block as far as it can. A pair missing a bounded join gives precisely the opposite phenomenon: a maximal family stops on one branch and misses a point of another. Harding's ladder permits this stopping at a nonprincipal cut even though every pair has a join.

\section{Quotients, gaps and completion}

\begin{proof}[Proof of Theorem~\ref{thm-forms-completion}]
The specified map $M(L)\to\QQ(S(L))$ respects and reflects the three displayed relations; the use of $a^+$ and $b^-$ permits equality at adjacent endpoints. Write its image as $U$. Every quotient $q=[a^\epsilon,b^\delta]$ with $a<b$ has the middle piece $[a^+,b^-]$, an initial piece $[a^-,a^+]$ if $\epsilon=-$, and a terminal piece $[b^-,b^+]$ if $\delta=+$. A vertical quotient forms its own single piece. Write $D(q)$ for these pieces. For $r=[v,w]$, orthogonality to a piece $[c_i,c_{i+1}]$ requires $c_{i+1}\le v$ or $w\le c_i$. A switch from the first condition to the second across a shared endpoint would imply $w\le v$. A switch in the other direction is impossible by the order of the endpoints. Hence $q\perp r$ exactly when all pieces of $q$ are orthogonal to $r$.

For $B\subseteq U$, extend $B$ to $E(B)=\{q:D(q)\subseteq B\}$. Since $D(b)=\{b\}$ for $b\in U$, its trace is $B$. The piece test twice gives $E(B)^\perp=E(B^{\perp_U})$. A quotient belongs to a polar in the full space precisely when every one of its pieces does. Every closed set is itself a polar, hence is the extension of its trace. Polar preservation now proves the first assertion, including closure of the traces.

For bounded $P$, write $F(c)$ for the proposed image of an even chain $c$. The complement chain specifies the blocks left between successive blocks of $c$, including initial and terminal gaps to the bounds of $P$; omit zero-length gaps. A proper quotient disjoint from each block of $c$ lies in one such gap. Indeed the blocks lying wholly on its left form an initial segment and all the others lie wholly on its right. Conversely every quotient inside a gap is disjoint from all the blocks. Thus $F(c)^\perp=F(c^\perp)$ and $F(c)$ is closed. Testing the maximal quotient of every block shows $F(c)\subseteq F(d)$ exactly when $c\le d$. For a closed set $X$, each $q\in X$ brings with it all its subquotients, since every test disjoint from $q$ is disjoint from its subquotients. Thus $X$ is the join of the one-block images for its members. Applying the same fact to $X^\perp$ gives meet-density. The characterization of MacNeille completion \cite[\S1, p.~94]{Harding} gives the second assertion. The singleton case is immediate.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-forms-harding}]
Incomparable $x,y$ with meet $m$ and join $j$ have, for either choices of signs, meet $m^+$ and join $j^-$ in $S(L)$. For comparable copies take the smaller and larger copies. Thus $S(L)$ is a bounded lattice. Apply Theorem~\ref{thm-forms-completion} and Harding's Proposition~2.1 \cite{Harding}. If $L$ is complete, $S(L)$ is complete: the supremum of a nonempty set with base supremum $s$ is its highest copy at $s$ if present, and $s^-$ otherwise. Infima are dual. Empty sets are covered by the bounds. Every nonempty intersection of closed intervals of a complete lattice has a least and a greatest element. Proper containment of two such intervals forces distinct lower endpoints or distinct upper endpoints; these endpoints give the required pair in the larger interval.

To check the assertion for the ladder, call the increasing copy of $\omega$ its lower half $T$ and the decreasing copy its upper half $V$. Set $I=T\times\{0,1\}$ and $J=V\times\{1\}$. In $L$ the upper bounds of $I$ are $J$ and the lower bounds of $J$ are $I$. In $P=S(L)$ the sets $A=S(T\times\{0\})$ and $B=S(I)$ are intersections of closed intervals with common left endpoint $\min P$: take right endpoints $(v,0)^+$ for $A$, and $(v,1)^+$ for $B$, over $v\in V$. There is no upper bound for $A$ in $B$. The only lower bound for $A$ in $B$ is $\min P$, which cannot be the upper endpoint of a proper interval in $B$. Thus $A\subsetneq B$ violates the criterion. The underlying ladder is Harding's lattice $L_0$ \cite[Corollary 2.2, p.~98]{Harding}; the calculation tests its split order.
\end{proof}

\begin{lemma}\label{lem-forms-delete}
Let $m$ be an element of a poset $V$. Assume every open interval $(m,b)$ for $m<b$ is nonempty with infimum $m$ in $V$, and each $(a,m)$ for $a<m$ is nonempty with supremum $m$. Then trace induces an isomorphism of complete ortholattices from $\CalC(\QQ(V))$ to $\CalC(\QQ(V\setminus\{m\}))$.
\end{lemma}
\begin{proof}
For a quotient $q$ not incident with $m$, set $A(q)=\{q\}$. For $q=[m,b]$, take $A(q)=\{[z,b]:m<z<b\}$; for $q=[a,m]$, take all $[a,z]$ with $a<z<m$. A test $r=[u,v]$ is disjoint from all $[z,b]$ exactly when either $b\le u$ or $v\le z$ for every $z\in(m,b)$. The latter means $v\le m$. Thus $r\perp q$ exactly when $r$ is disjoint from every member of $A(q)$. Reversal handles the other incidence. As in Theorem~\ref{thm-forms-completion}, the extension $F\mapsto\{q:A(q)\subseteq F\}$ commutes with polars, has trace $F$, and reconstructs any polar from its trace. This proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-forms-puncture}]
$D$ is a closed subset of the real interval $[-1,1]$ containing its endpoints, hence a complete chain. Its square $C$ is complete with coordinatewise operations. In $P$, the common upper bounds of $(-1,0)$ and $(0,-1)$ are the nonzero pairs with nonnegative coordinates. A least one would be below every $(1/n,0)$ and $(0,1/n)$, and hence would be the missing origin $m$. The extrema $(-1,-1),(1,1)$ survive the deletion.

We give the trace proof at once for $C$ and for the poset $B$ formed by doubling every element of $C$ except $m$, with the same order convention as $S(L)$. Both ambient orders are complete. Indeed to take a supremum in $B$, take the base supremum in $C$, and use the largest copy present above this base if it occurs among the inputs, or the lowest copy at that base if it does not. Infima follow by reversing the order.

In either $V=C$ or $V=B$, put $U=V\setminus\{m\}$. For an endpoint $b>m$, take a coordinate of its base strictly greater than zero and move that coordinate of $m$ to $1/n$, fixing the other coordinate at zero. For all large $n$ the moved bases lie strictly between the endpoint bases. Use the lower copy there in $B$. The resulting sequence decreases to $m$ in the order sense, by the coordinate infimum formula and the single fibre at $m$. Hence $(m,b)$ has infimum $m$. The dual construction with $-1/n$ gives supremum $m$ on the other side. Lemma~\ref{lem-forms-delete} identifies the logics of $V$ and $U$. Theorem~\ref{thm-forms-completion} identifies $\CalC(\QQ(V))$ with the MacNeille completion of $K(V)$. Since $V$ is complete, the interval-intersection argument in the proof of Corollary~\ref{cor-forms-harding} and Harding's Proposition~2.1 give orthomodularity. For $V=C$ this proves Jen\v ca's conjecture. For $V=B$, $U=S(P)$, and another application of Theorem~\ref{thm-forms-completion} proves the assertion for the point symbols.
\end{proof}

\section{A classification without global bounds}

Call a pairwise orthogonal subset of $X$ a basis if it is maximal among such subsets of $X$. Dacey's criterion states that the logic is orthomodular precisely when every basis of every closed $X$ has closure $X$ \cite[Theorem 3.3]{Jenca}.

\begin{lemma}\label{lem-forms-trace}
If $P$ is a conditional lattice in which every chain is finite, $\CalC(\QQ(P))$ is orthomodular.
\end{lemma}
\begin{proof}
Adjoin new bounds to form a lattice $H$. A pair lacking an upper bound in $P$ has join the new top; the corresponding rule for meets uses the new bottom. Every chain in $H$ is finite. Let $X$ be closed in $\QQ(P)$, and take its closure $Z$ in $\QQ(H)$. Its trace on $\QQ(P)$ equals $X$: every old test orthogonal to $X$ is still a test in the larger space. Extensivity gives the reverse inclusion.

The maximal quotients of $Z$, ordered by containment, cover $Z$ by their subquotients. Indeed a strictly ascending infinite sequence for containment forces an infinite monotone subsequence of distinct left or right endpoints. If there were an element below no maximal element, such a sequence could be chosen recursively. Distinct maximal quotients have strictly separated endpoints. For nonorthogonal $[a,b],[c,d]$ their common tests are exactly those left of $a\wedge c$ or right of $b\vee d$: a test strictly between the two would imply they were orthogonal. Thus their enclosing quotient belongs to $Z$. For two touching quotients the concatenation argument in Theorem~\ref{thm-forms-completion} gives the same conclusion. Both possibilities contradict maximality. This is the argument of Jen\v ca's Lemmas 4.7--4.8 \cite{Jenca}; existence of maximal quotients and finiteness of their ordered endpoint set are ensured here by the chain condition. There are only finitely many maximal quotients, since their endpoints together form a chain.

Trace their blocks onto $\QQ(P)$. The nonempty traces consist of quotients inside one interval $[a,b]$, below one endpoint $b$, above one endpoint $a$, or in the whole space. They are mutually orthogonal. A basis of $X$ restricts to a basis in each block. In a nonempty block its basis is nonempty, finite, and totally ordered left to right. Successive intervals touch, since a gap would admit a new quotient. In a two-ended block their concatenation begins at $a$ and ends at $b$, by the same maximality. It therefore has precisely the polar of that block. In a block below $b$ the last endpoint is $b$ and the first is minimal in $P$; no proper test quotient lies below a minimal endpoint. Its polar again coincides with the block polar. The block above $a$ follows by reversal. For the whole space a maximal orthogonal family has empty polar. Intersecting these equalities gives equality of the basis polar and $X^\perp$, also when $X$ is empty. Dacey's criterion proves the assertion.
\end{proof}

\begin{corollary}\label{cor-forms-kcomplete}
For a bounded lattice $L$, $K(L)$ is complete precisely when every chain of $L$ is finite.
\end{corollary}
\begin{proof}
For the forward obstruction, an infinite linearly ordered set contains an infinite strictly increasing or strictly decreasing sequence. Indeed enumerate a countably infinite subset; either infinitely many terms dominate every later term, or after the last such term an increasing subsequence can be chosen recursively. By duality take an increasing sequence $x_0<x_1<\cdots$. In $\CalC(\QQ(L))$ close the family of quotients $[x_{2i},x_{2i+1}]$. The closure excludes every intervening $[x_{2i+1},x_{2i+2}]$, since those quotients are orthogonal to the family. A finite list of blocks containing all the chosen quotients must contain two of them in one block and hence an intervening quotient. The closure is therefore outside the image of $K(L)$ under Theorem~\ref{thm-forms-completion}. A complete lattice equals its MacNeille completion, so $K(L)$ is incomplete. Conversely, if every chain is finite, apply the maximal-quotient argument of Lemma~\ref{lem-forms-trace} directly in the bounded lattice $L$. Every closed set is a finite list of strictly separated blocks. The characterization by completion gives the result. This direction also follows from Harding and Kornell's description of completions for lattices with finite or $\omega+1$ maximal chains \cite[Proposition 3.13]{HK}.
\end{proof}

The sentence before Corollary~2.1 of \cite[p.~97]{Harding} states the stronger condition of finiteness. An infinite lattice consisting of a bottom, a top and infinitely many incomparable atoms between them has only finite chains. Its Kalmbach lattice is therefore complete by Corollary~\ref{cor-forms-kcomplete} and is infinite since the one-block images of distinct atoms differ. Harding and Kornell state the complete-base orthomodularity consequence of Harding's criterion explicitly \cite[Theorem 3.4]{HK}. Harding's Corollary~2.1 remains valid: its proof applies Proposition~2.1 to a complete lattice containing the original base and uses the induced Kalmbach sublattice inclusion, independently of the finiteness sentence.

\begin{proof}[Proof of the orthomodular assertion in Theorem~\ref{thm-forms-class}]
For a conditional lattice, the meet and join formulas of Corollary~\ref{cor-forms-harding} apply whenever the corresponding bounds exist. Splitting preserves the chain condition. Lemma~\ref{lem-forms-trace} and Theorem~\ref{thm-forms-completion} give sufficiency.

Conversely suppose $x,y$ have upper bounds $U$ but no join. Put $I=U^\downarrow$, the common lower bounds of $U$. Then $I^\uparrow=U$, $I\cap U=\varnothing$, and every element of $I$ lies strictly below every element of $U$. The nonempty $I$ has no greatest element. Choose two distinct maximal elements $a,b$ of $I$ and a minimal element $m\le a$ of $L$. These choices follow from the chain condition: every nonempty subset has maximal and minimal elements, and every element lies below a maximal one in the subset.

In $\QQ(S(L))$ the quotient sets $X=\QQ(S(I))$ and $Y=\QQ(S(U))$ are each other's polars. For if $q\perp X$, testing all vertical quotients over $i\in I$ puts $q$ above each. Were it below any one, both its endpoint bases would lie in the ideal $I$, contradicting irreflexivity. Its lower endpoint base thus belongs to $I^\uparrow=U$, and so does its upper endpoint base. The converse follows from strict separation, and the dual argument gives $Y^\perp=X$. In $X$, $[m^-,a^+]$ by itself is a basis: no quotient of $S(I)$ can be placed before or after it. For any $u\in U$, the quotient $[a^+,u^-]$ is orthogonal to this basis and fails to be orthogonal to $[b^-,b^+]\in X$. The basis does not span. Dacey's criterion and Theorem~\ref{thm-forms-completion} exclude orthomodularity. Reversal handles a missing bounded meet.
\end{proof}

\begin{proof}[Proof of the Boolean assertion in Theorem~\ref{thm-forms-class}]
For a nonisolated $x$, the singleton $\{p_x\}$ is closed. To separate any $z\ne p_x$ from its closure, use $z$ itself if $z\perp p_x$. Otherwise choose $u$ strictly comparable with $x$. For $u>x$, the interval $i_{xu}$ is orthogonal to $p_x$. A different point $p_y$ nonorthogonal to $p_x$ has $y$ incomparable with $x$, and hence is nonorthogonal to $i_{xu}$. A nonorthogonal interval $i_{ab}$ has $x\nleq a$ and $b\nleq x$, and therefore also $u\nleq a$. It, too, is nonorthogonal to $i_{xu}$. For $u<x$ reverse the order. Distinct closed point singletons have zero meet; in a Boolean algebra they would have to be orthogonal. This forces comparability of every two nonisolated elements.

Conversely take the chain $D$ of nonisolated elements. In a chain any two nonorthogonal proper quotients contain the common proper quotient whose endpoints are the larger left and smaller right endpoint. Closed sets of proper quotients are closed downwards under containment. Thus two such closed sets with zero intersection are orthogonal. This characterizes Boolean ortholattices \cite[\S2, Proposition 2.3]{Jenca}, so Theorem~\ref{thm-forms-completion} applies to $S(D)$. Adjoining isolated vertices to a nonempty orthogonality graph changes only its top closed set: the polar of a nonempty set of old vertices gains no new vertex, and the polar of any set meeting the added vertices is empty. For a nonempty old graph the empty set remains closed. Thus the two logics are isomorphic by replacing the old top with the new one. If $D$ is empty the graph is edgeless. It has two supports if nonempty and one if empty.
\end{proof}

\begin{example}\label{ex-forms-square}
Let $L$ have two minima $a,b$ and two maxima $c,d$, each minimum below both maxima. The proper-interval space alone has two supports. In the full space, $\{p_a\}$ and $\{p_a,p_b\}$ are closed and
\[
 \{p_a,p_b\}\cap\{p_a\}^\perp=\varnothing.
\]
Indeed, the first is closed by the singleton argument, while the polar of the second is $\{p_c,p_d\}$, whose polar is $\{p_a,p_b\}$. This exhibits the obstructing inclusion in the orthomodular law. As a second check, in the disjoint union of two two-element chains the two proper quotients have no orthogonality. The double polar of one of them contains both, whereas its interval ideal contains only itself. This corrects the unrestricted wording of Corollary 4.5 in the arXiv version of \cite{Jenca}. For bounded $P$ the formula holds: if $[r,s]$ is not contained in $[x,y]$, either $x\nleq r$ and $[0,x]$ separates it, or $s\nleq y$ and $[y,1]$ separates it. The test used in either case is proper. This is why Lemma~\ref{lem-forms-trace} checks the polars inside each traced block.
\end{example}

\begin{proposition}\label{prop-forms-block}
For every lattice $P$ and $a<b$ in $P$, the subquotients of $q=[a,b]$ form a closed set, and every basis of this set spans it. In an arbitrary bounded poset the first conclusion holds but the second can fail.
\end{proposition}
\begin{proof}
Write $Z$ for the subquotients. A test $[r,s]$ external to $Z$ has either $a\nleq r$ or $s\nleq b$. In a lattice $[r\wedge a,a]$ in the first case and $[b,b\vee s]$ in the second is a proper quotient orthogonal to $q$ and nonorthogonal to the test. Containment gives $Z\subseteq\cl\{q\}$, so equality follows. Bounded posets admit the replacement tests in Example~\ref{ex-forms-square}.

For any basis $D$ of $Z$, take $[r,s]\perp D$. If there are members of $D$ both below and above this test, $[r,s]$ itself lies in $Z$ and could enlarge $D$. Suppose every member lies below it. All their upper endpoints are at most $b\wedge r$. If $b\nleq r$, the interval $[b\wedge r,b]$ belongs to $Z$ and enlarges the nonempty $D$. Thus $b\le r$. Dually, if all members lie above the test, $s\le a$. Hence $D^\perp=Z^\perp$, even for an infinite basis.

To see the limit of Lemma~4.6 of the arXiv version of \cite{Jenca}, take the chain $0<1<2<\cdots$, add two incomparable common upper bounds $b,c$, and a top $t$ above them. The subquotients of $[0,b]$ form a closed set, by boundedness. The intervals $[n,n+1]$ for all nonnegative integers $n$ are a basis of this set. A proper subquotient starting at a finite integer meets its successor interval nonorthogonally, and none can start at $b$. But $[c,t]$ is orthogonal to the basis and nonorthogonal to $[0,b]$. The lemma's enumeration of an arbitrary basis as a finite list therefore needs a hypothesis. The finite bounded classification in \cite[Theorem 4.10]{Jenca} is unaffected.
\end{proof}

\section{Scope and finite examples}

The order condition in Theorem~\ref{thm-forms-class} is decisive without a global bound as long as all chains are finite. For orders with infinite chains, Corollary~\ref{cor-forms-harding} gives an exact interval criterion for bounded lattices. Theorem~\ref{thm-forms-puncture} and Harding's ladder show that conditional binary joins and meets are neither necessary nor sufficient beyond the chain condition. An intrinsic criterion of comparable simplicity for unbounded orders with infinite chains remains to be found. A lower ideal may have no maximal element, and a basis may approach a cut without reaching an endpoint. The proofs above identify where those phenomena enter.

The finite orthogonality graphs, their closed sets and the Kalmbach block images can be computed directly on naturally labelled posets of up to four elements. The examples include the four-point square, a chain, and an antichain. Deleting the centre from a finite three-by-three grid destroys orthomodularity of its proper-quotient logic: the lost endpoint has an immediate neighbour, so Lemma~\ref{lem-forms-delete} does not apply.

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, wrote the mathematics and the text, except the sentence crediting Michel Hua in Section~1, which Claude Opus~5.5 (Anthropic) at effort max wrote. Gemini~4 Neon (Google) at extra high effort proofread the paper. No human has checked this paper. This paper is dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}.

\begingroup\raggedright\endgroup
\end{document}